\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={Functions of semimartingales and the geometry of quadratic occupation},pdfauthor={Xuyang Peng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{main}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cU}{\mathcal U}
\newcommand{\ind}{\mathbf1}
\newcommand{\dd}{\,d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\cad}{c\`adl\`ag}
\allowdisplaybreaks[2]
\title{Functions of semimartingales and the geometry\\of quadratic occupation}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A real-valued Borel function on a finite-dimensional space takes every semimartingale to a semimartingale if and only if it is locally a difference of convex functions. This answers a question of Çinlar, Jacod, Protter and Sharpe and proves the converse asked by Émery and Zheng. Bounded martingales driven by one real Brownian motion suffice, even with volatility of norm zero or one and only deterministic signed sums of the output as tests. With a time variable, the exact condition is that the two spatially convex terms can be chosen nondecreasing and right-continuous in time. We give a common convex control criterion for Banach-valued outputs with the Radon--Nikodým property, and for arbitrary targets on the line.

For a fixed input we characterize preservation by all Banach-valued maps with locally Lipschitz derivative. The terminal matrix of continuous quadratic covariations, distributed over the positions of the process, must agree with an integrable matrix field on Hessians. For Itô processes under power bounds on increments this is equivalent to volatility of rank at most one. In dimension at least two, failure is Baire generic among continuous unit directions driven by one real Brownian motion. The distinction also governs simultaneous dyadic quadratic variation of Lipschitz transforms.
\end{abstract}

\section{Introduction}

Meyer's convex transformation theorem \cite[Théorème 8, p.~361]{Meyer} gives a nonsmooth calculus for semimartingales with jumps in any finite dimension. In one dimension, testing on Brownian motion alone forces a function to be locally a difference of convex functions \cite[Theorems 5.5--5.6]{CJPS}. At the end of their discussion of Brownian motion, Çinlar, Jacod, Protter and Sharpe \cite[p.~198, end of Section~5]{CJPS} asked for the class of functions operating on \emph{every} multidimensional semimartingale. They observed that such a function must be locally DC along every $C^2$ curve. A specified Brownian motion in dimension at least two misses even a change at a single point away from its start. Émery and Zheng \cite[p.~509, after Théorème~1]{EZ} asked whether local differences of convex functions exhaust the functions operating on semimartingales, emphasizing the case of Euclidean space of dimension greater than one. Protter and San Martin \cite[p.~363]{PS} describe the same gap in the change-of-variables theory.

We use the usual conditions on filtrations. Processes are \cad, and a transformation is taken in the original filtration unless explicitly specified. A function is locally DC if in a convex neighbourhood of each point it is the difference of two finite continuous convex functions.

\begin{main}\label{A}
Let $1\le d<\infty$. A Borel function $f:\R^d\to\R$ is locally DC if and only if $f(X)$ is a semimartingale for every $\R^d$-valued semimartingale $X$ on every stochastic basis. For necessity it suffices to test bounded continuous martingales from zero on one real Brownian filtration.
\end{main}

\subsection*{How little needs to be tested?}

We prove the following strengthening of Theorem~\ref{A}. It is enough that for each bounded martingale
\[
 M_t=\int_0^t u_s\dd W_s,\qquad 0\le t\le1,\qquad |u_s|\in\{0,1\},
\]
with predictable $\R^d$-valued $u$ in the usual filtration of one standard real Brownian motion, the family
\[
 \left\{\sum_{i=1}^{2^m}e_i\big(f(M_{i2^{-m}})-f(M_{(i-1)2^{-m}})\big):
 m\ge0,\ e_i\in\{-1,0,1\}\right\}
\]
be bounded in probability. The coefficients are deterministic.
The tightness is separate for each $M$. In particular it suffices that each of these outputs have a semimartingale modification in its own filtration. This reduction in the information available to the test will follow by putting the choice of a sign into the times at which the input moves.

There is a second issue when one argument of the function is time. Call a finite real function on a product of an interval and a ball \emph{increasing and convex} if it is nondecreasing and right-continuous in time and convex in space. A clock is an adapted nonnegative nondecreasing finite \cad\ process.

\begin{main}\label{B}
For Borel $F:[0,\infty)\times\R^d\to\R$, the following are equivalent.
\begin{enumerate}
\item $F(t,X_t)$ is a semimartingale for every semimartingale $X$.
\item $F=G-H$ globally for two increasing and convex functions.
\item $F(C_t,X_t)$ is a semimartingale for every clock $C$ and semimartingale $X$.
\end{enumerate}
In the first test one can restrict to bounded continuous martingales in the usual filtration of one real Brownian motion, with arbitrary constant initial values.
\end{main}

Lowther \cite{LowtherMO,Lowther} proposed decompositions of this kind in studying the conjecture that every time-decreasing, spatially convex function of one space variable preserves semimartingales. His equivalent formulations of that conjecture include a backward construction by convex envelopes and a uniform mean variation bound. Dabrowski \cite{Dab} disproved the conjecture by a continuous example with a bounded continuous martingale, and also gave a separation between the two time orientations of the decomposition problem. Theorem~\ref{B} decides the preservation question for each individual function, with no monotonicity or convexity hypothesis on $F$ itself. Section~\ref{sec:geometry} gives the corresponding statement with geodesic convexity and connection martingales.

\subsection*{The two uniformity problems}

On a finite binary martingale tree one can measure the departure from affinity by summing absolute conditional mean increments. Kalton, Konyagin and Veselý \cite[Lemma 2.4 and Remark 2.8]{KKV} characterize DC functions and mappings by bounds on the expectation of such sums. Our local, time-dependent form also gives the exact minimum oscillation of the sum of the two convex terms. A semimartingale hypothesis on each process separately gives no such uniform expectation bound at the outset.

To obtain such a bound, we optimize with a depth cap but with the initial point and initial time free. The value bounds the conditional expected continuation from \emph{every} node. Stopping a near maximizer converts large expectation into a gain of prescribed size with probability as close to one as desired. We place these tests on disjoint time intervals, connecting them by martingales. This works even when the intervals have no first member. In the autonomous Hilbert space case a second use of the martingale structure controls the total time needed at unit speed.

For a real Banach space $E$ we call $X$ a \emph{strong semimartingale} if
\[
X=X_0+M+B
\]
where $M$ is a Bochner local martingale and $B$ is adapted of locally finite norm variation, both starting at zero. All random variables are strongly measurable and paths are \cad\ in norm. For a map $f:E\to Y$, local DC means that locally there is one continuous convex $g$ such that $g+y^*f$ is convex for every $y^*\in Y^*$ of norm at most one, with $f$ continuous. The common control matters when the target is infinite dimensional.

\begin{main}\label{C}
Let $E,Y$ be real Banach spaces and $f:E\to Y$ Borel. If $Y$ has the Radon--Nikodým property, then $f$ takes every strong semimartingale to a strong semimartingale if and only if $f$ is locally DC. For $E=\R$ this holds for every $Y$, and testing the actual composition on standard Brownian motion on $[0,1]$ suffices. For $E=\R^2$ it fails for $Y=c_0$, even for a compactly supported $C^{1,1}$ map with smooth coordinates and a common quadratic control.
\end{main}

Here $C^{1,1}$ means continuously Fréchet differentiable with Lipschitz derivative. To see the obstruction, reverse the quantifiers. Fix the input $X$ and allow all target spaces and all maps in this smoothness class. A scalar Itô formula in every coordinate of a $c_0$-valued map supplies drift coordinates. The problem is whether these coordinates tend to zero. Failure will be detected by arbitrarily small scalar functions with uniformly bounded Hessians.

For an $\R^d$-valued semimartingale on $[0,T]$ define the matrix measure
\begin{equation}\label{eq:Q}
 Q_t(D)=\int_{(0,t]}\ind_{\{X_{s-}\in D\}}\dd[X,X]^c_s ,
\end{equation}
using the continuous part of the matrix of quadratic covariations. We call it the quadratic occupation measure. We write $A:B=\tr(A^\top B)$.

\begin{main}\label{D}
The following conditions on $X$ are equivalent.
\begin{enumerate}
\item For every real Banach space $Y$ and every $f\in C^{1,1}_{\loc}(\R^d;Y)$, $f(X)$ is a strong semimartingale.
\item The same holds for compactly supported $C^{1,1}$ maps into $c_0$ with smooth scalar coordinates.
\item Almost surely $Q_T$ agrees on Hessians with an $L^1$ matrix field. More precisely, in a flat torus obtained by identifying opposite faces of a cube containing the path closure in its interior, there is a symmetric $H\in L^1$ with
\[
 \int D^2u:dQ_T=\int D^2u:H\dd x
 \quad\text{for all smooth periodic }u .
\]
\end{enumerate}
This condition is independent of the cube. When it holds, $dQ_T/d\tr Q_T$ has rank one almost everywhere for $\tr Q_T$.
\end{main}

For smooth finite-dimensional approximations to a $C^{1,1}$ map, the integrals against the input drift and the jump remainders converge in variation. Condition 3 gives convergence of the continuous second-order term. The martingale term is then recovered by subtraction, without a stochastic integration theorem for the target.

The terminal time suffices because the trace measure is carried by a set of zero two-dimensional Hausdorff measure. Projection to coordinate planes and the structure theorem of De Philippis and Rindler \cite{DPR} then force rank one. Every earlier quadratic occupation measure is obtained by multiplying the terminal one by a scalar density.

\begin{main}\label{E}
Suppose $X=X_0+\int\sigma\dd W+R$ with $W$ finite-dimensional Brownian motion, $\sigma$ bounded and progressively measurable and $R$ a semimartingale with $[R,R]^c=0$. Assume, for some $\alpha,\beta>0$, as $h\downarrow0$,
\begin{equation}\label{eq:rates}
\begin{split}
 \E\int_0^{T-h}\|\sigma_{s+h}-\sigma_s\|_{\HS}^2\dd s&=O(h^{2\alpha}),\\
 \E\int_0^{T-h}|R_{s+h}-R_s|\dd s&=O(h^{1/2+\beta}).
\end{split}
\end{equation}
Then the conditions of Theorem~\ref{D} hold exactly when $\rank\sigma\le1$ almost everywhere for $ds\dd\PP$.

For $d\ge2$ there is a dense $G_\delta$ set of $v\in C([0,1],S^{d-1})$ in the uniform topology for which $X=\int v\dd W$, driven by a single real Brownian motion, fails these conditions. Even the density of $Q_1$ with respect to its trace has rank one almost everywhere in these examples.
\end{main}

The positive result uses the regularity of one-dimensional Brownian occupation after freezing the noise direction. For the negative result we show that the norm of the Hessian test on \emph{every} matrix measure absolutely continuous with respect to Brownian occupation in dimension at least two is as large as possible. The proof combines the Brownian germ at a typical time with a joint system of differential constraints. Fast oscillation of a continuous unit direction then gives the assertion by Baire category. The last section shows how the same distinction affects pathwise quadratic variation when one null set must work for all real Lipschitz functions.

\begingroup
\small
\tableofcontents
\endgroup

\section{Convex controls on a cylinder}\label{sec:trees}

All time intervals below are relatively open in $[0,\infty)$ unless endpoints are indicated. We use open cylinders $Q=I\times D$ with $D$ a ball in $E$. Let $F:[0,\infty)\times E\to Y$ be Borel.

\begin{definition}\label{def:control}
A control on $Q$ is a bounded scalar function $g$ such that
$g+y^*F$ is increasing and convex for every $\|y^*\|\le1$. We require $F$ to be bounded on $Q$ when speaking of a local control.
\end{definition}

For $Y=\R$, a bounded decomposition $F=G-H$ gives $g=G+H$, and conversely $G=(g+F)/2$, $H=(g-F)/2$. All the functions $g+y^*F$ have a common spatial Lipschitz bound on the concentric half-ball by extrapolating chords. Also
\begin{equation}\label{eq:temporal}
 \|F(t,x)-F(s,x)\|\le g(t,x)-g(s,x)\qquad(s<t).
\end{equation}
This gives norm right continuity and norm left limits in time. For time-independent maps, existence of local controls is exactly local DC, by taking a time slice or extending a spatial control constantly in time.

\subsection{A finite optimization}

Use any strictly increasing finite grid $s_0<\cdots<s_m$ in $I$. Start at any deterministic point $Z_0\in D$, and at every node $x$ of the tree let a fresh fair bit choose between $x\pm u\in D$. We allow $u=0$. The filtration includes all bits used, even at idle steps. Write $\E_{i-1}$ for conditional expectation before step $i$, and put
\[
 U_i=F(s_i,Z_i),\qquad
 D_j(U)=\sum_{i=1}^j\|\E_{i-1}(U_i-U_{i-1})\| .
\]
Let $V_n(Q)$ be the supremum of $\E D_m(U)$ for $m\le n$, including the empty test. Put $V(Q)=\sup_n V_n(Q)$.

\begin{proposition}\label{prop:control}
Suppose $\|F\|\le K$ on $Q$ and the time sections are norm right-continuous. Then
\[
 V(Q)=\min_g\osc_Q g
\]
whenever the value is finite, and there is no control when it is infinite. At a specified starting pair $(s,x)$ the unrestricted value $v(s,x)$, in the finite case, is the least nonnegative function $w$ for which $-w$ is a control.
\end{proposition}
\begin{proof}
If $g$ is a control, the conditional mean increment of $g(s_i,Z_i)$ dominates the step cost by Jensen's inequality and time monotonicity. Telescoping gives $v(s,x)\le \sup_Q g-g(s,x)$.

Conversely suppose $V(Q)<\infty$. For $s<t$ and $2x=y+z$ one has
\begin{equation}\label{eq:bellman}
 v(s,x)\ge \frac{v(t,y)+v(t,z)}2+
 \left\|\frac{F(t,y)+F(t,z)}2-F(s,x)\right\|.
\end{equation}
Indeed, start with the indicated move and continue with two near optimizers. Merge their time grids by waiting before each original move. Inserting times can only increase mean variation by the tower property and the triangle inequality. The extra bits can be ignored.

Taking $y=z$ shows that $v$ is nonincreasing in time. Delaying just the first time of any fixed nonempty test by a small amount changes its expectation arbitrarily little. Taking near optimizers proves right continuity. Letting $t\downarrow s$ in \eqref{eq:bellman} gives spatial midpoint convexity of $-v+y^*F$ for every $\|y^*\|\le1$. Bounded midpoint convex functions are convex on an open ball. Indeed one can extrapolate a short chord from its starting point by a dyadic factor $2^k$, obtaining an upper bound for the increment by $2^{-k}$ times the oscillation. The opposite chord gives a lower bound by midpoint convexity. This proves continuity, and dyadic interpolation gives convexity. The case $y=z$ gives time monotonicity of all these functions, so $-v$ is a control. Its oscillation is at most $V(Q)$. Applying the first bound to $g=-w$ proves minimality.
\end{proof}

In the scalar case one may instead maximize the expectation of
\begin{equation}\label{eq:gains}
 S_j=\sum_{i=1}^j h_i(U_i-U_{i-1}),\qquad |h_i|\le1
\end{equation}
with stakes known before each step. Choosing the sign of the conditional mean increment gives exactly the same value. Thus in this case $V(Q)$ is the minimum of $\osc_Q(G+H)$ over bounded decompositions. For a given root the same value $v$ is obtained if one allows all continuous martingales staying in $D$ and all finite grids. Conditional Jensen for $-v\pm F$ gives the upper bound, and the interpolation in Section~\ref{sec:joining} realizes the trees. Conditional Jensen here follows by restricting to a separable range and using a countable family of affine minorants supporting the continuous convex function at a dense set of points.

\subsection{From an expectation to a likely large value}

\begin{lemma}\label{lem:large}
Suppose $F$ is bounded on $Q$ and $V(Q)=\infty$. For every $L>0$ and $0<\eta<1$ a finite tree has $D_m(U)\ge L$ with probability greater than $1-\eta$. For scalar $F$ a tree with stopped stakes in $\{-1,0,1\}$ can achieve $S_m\ge L$ with the same probability bound.
\end{lemma}
\begin{proof}
Write $Z_j'$ for either $D_j$ or the gain with optimizing signs. Choose $n$ with $V_n>(L+2K+1)/\eta$, where $K$ bounds $\|F\|$. As $V_n\le 2nK$ we can choose a tree of depth $m\le n$ with $\E Z_m'\ge V_n-1$. Stop at the first value at least $L$ or at the end. The stopped value is at most $L+2K$. At each hitting node the original continuation has conditional expected value, measured from that node, at most $V_n$. Its past is fixed, and its initial time and position are both allowed in the same optimization. Therefore, with $A$ the hitting event,
\[
 V_n-1\le L+2K+V_n\PP(A).
\]
For $D$ use monotonicity. For $S$ turn off the stakes after the hit.
\end{proof}

\section{Testing on one Brownian filtration}\label{sec:joining}

We first give the probabilistic half of the classification. This direction has no geometric hypothesis on the target.

\begin{lemma}\label{lem:tight}
For a bounded strong semimartingale $U$ on a compact interval the variables
\[
 D_\pi(U)=\sum_i\big\|\E[U_{t_i}-U_{t_{i-1}}\mid\F_{t_{i-1}}]\big\|
\]
are bounded in probability over finite deterministic partitions $\pi$.
\end{lemma}
\begin{proof}
Write $U=U_0+N+B$. With probability as close to one as desired a stopping time $\tau$ equals the terminal time, with $N^\tau$ a true martingale and $\E\Var(B^\tau)<\infty$. Indeed localize $N$ and stop also at a variation threshold. The variation before the crossing is bounded and the last value of $B^\tau$ is integrable by boundedness of $U$ and optional sampling for the localized martingale.

The expectations of $D_\pi(U^\tau)$ are bounded by $\E\Var(B^\tau)$. On the event of no early stop, the difference from $D_\pi(U)$ is bounded in absolute value by
\[
 2\|U\|_\infty\sum_i\PP(t_{i-1}<\tau\le t_i\mid\F_{t_{i-1}}).
\]
In fact on $\{\tau>t_{i-1}\}$ only a crossing can affect that conditional expectation. The sum has expectation at most one. This proves tightness.
\end{proof}

\subsection{Martingale connections}

On a deterministic interval $[s,t]$ choose between two endpoints known at $s$, by thresholding $(W_t-W_s)/\sqrt{t-s}$ at a normal quantile. Use the conditional expectation of the chosen endpoint at time $u\in[s,t]$. This martingale starts at the barycentre and stays on the segment. Up to time $t$ the conditional probability is given by a Gaussian distribution function with remaining variance $t-u$, so it extends continuously to the indicator at $t$ almost surely. Disjoint intervals supply independent randomizations. This realizes any of the finite trees in Section~\ref{sec:trees}, including the bits at idle nodes.

To connect $x$ to $y$ with probability $1-p$, use as other endpoint
\[
 x-\frac{1-p}{p}(y-x).
\]
Consider a tree in $D=B(a,r)$ with spare time on both sides of its grid. Start at $a$, connect to the root, run the tree and connect the leaf back to $a$. On failure of the first connection freeze until the end of the block. Both connections succeed except on an event of probability at most $2p$. The displacement from $a$, extended by zero before the block and by its last value afterwards, is a continuous martingale bounded in norm by $2r/p$. With a depth-zero tree this visits a specified point at a specified time.

For disjoint blocks choose $p_k,r_k>0$ with
\begin{equation}\label{eq:sum}
 \sum_k 2p_k<1/8,\qquad \sum_k r_k/p_k<\infty .
\end{equation}
Add their displacement martingales to $a$. The sum converges uniformly with a deterministic bound. It is a bounded continuous martingale even for intervals accumulating from the right, where there may be no first block. On joint success each block starts and ends at $a$. An event of probability $q$ for an ideal tree therefore occurs with all connections successful with probability at least $q-1/8$. This estimate requires no independence between gains and connections.

\begin{proposition}\label{prop:necessary}
Suppose that for every bounded continuous $E$-valued martingale $M$ with constant initial value in the usual filtration of a single real Brownian motion, $F(t,M_t)$ admits a strong semimartingale modification in this filtration. Then $F$ has local controls.
\end{proposition}
\begin{proof}
Constant tests force right continuity of $F(\cdot,x)$ and left limits in norm. Indeed the modification agrees simultaneously at any specified countable set of times, so one can test sequences at each time and interleave two sequences for the left limit.

If $F$ is locally unbounded at $(b,a)$, right continuity at each fixed spatial point lets us choose points of arbitrarily large norm of $F$ arbitrarily close to $(b,a)$ with times different from $b$. Choose one side where this is possible. Take strictly monotone times $s_k\to b$ on that side and $\|x_k-a\|<r_k$ with $\|F(s_k,x_k)\|\ge k$, using \eqref{eq:sum}. Disjoint depth-zero blocks visiting these points contradict boundedness of the modified path on a compact interval with positive probability.

Now suppose no control exists near $(b,a)$. On all sufficiently small centered cylinders, $\|F\|\le K$ and $V=\infty$. At least one open time side of each such cylinder has infinite value. To see this, shift the times of a given finite tree slightly to the right to miss $b$, at arbitrarily small cost by right continuity. Its expected cost is bounded by the two side values plus $2K$ for the single step crossing $b$, conditioning at the first node on the later side. At $b=0$ just shift into the right side. By nesting we can use the same side at every sufficiently small scale.

Choose successive tests on that side with $D_m\ge k$ with probability greater than $7/8$ by Lemma~\ref{lem:large}. Shrink the next cylinder to miss the entire previous block including connections. Choose the radii in \eqref{eq:sum} small enough that even with failures the resulting sum of martingales remains in the ball of boundedness. Work on a compact time interval of boundedness containing all blocks. The output modification is bounded there by agreement on a countable dense set including the endpoint.

At the start of any tree step it is known whether all earlier blocks in chronological order returned successfully and the present root connection succeeded. On this event the next conditional mean increment in the Brownian filtration is the prescribed tree increment in conditional mean, since the next bit is fresh. In computing this expectation we impose no condition on the return from the current leaf. Including the grid of block $k$ in a partition gives $D_\pi\ge k$ with probability at least $3/4$, contradicting Lemma~\ref{lem:tight}.
\end{proof}

\subsection{Observation of the scalar output}

\begin{proposition}\label{prop:own}
If $Y=\R$ and all time sections of $F$ are continuous, the conclusion of Proposition~\ref{prop:necessary} follows even if each output is tested only in its own usual natural filtration.
\end{proposition}
\begin{proof}
In the preceding proof local boundedness and the one-sided choice are unchanged. Use the stopped gains in Lemma~\ref{lem:large}. We describe how to earn at least the stopped gain minus one, on the successful paths, using simple predictable stakes based on output observations only.

Replace an edge from $(s,x)$ to $(t,x\pm u)$ by a wait at $x$ and a split just after $t$. Give all parent histories arriving at $t$ separate deterministic slots in a short interval following $t$. A path moves only in the slot for its parent. Use the prescribed stake of that history deterministically throughout its slot on every path. The desired spatial contribution on the active path is the stake times $F(t,x\pm u)-F(t,x)$. The sum of errors, including temporal changes on inactive slots, can be made arbitrarily small uniformly over the tree. Indeed all slot endpoints take values in a fixed finite set of spatial points. Keep these intervals disjoint and inside the block and adjust the final connection accordingly.

On a waiting interval $[l,r]$ there are finitely many possible continuous output curves $c_j$. For any $\epsilon>0$ one simple strategy earns at least $|c_j(r)-c_j(l)|-\epsilon$ on each of them. Group them by the observed initial value. For an identical group use the sign of the total increment. Otherwise let $d$ be the last time up to which all curves in the group agree starting at $l$. Trade with the sign of the common increment to $d$. Wait without trading to a time just after $d$ when their values differ, losing at most $\epsilon/2$ in displacement on each curve. Split by the observed value and proceed by induction on the group size with tolerance $\epsilon/2$. The triangle inequality gives the claim. Merge the finitely many deterministic observation times into one grid and take zero stakes on unexpected observations.

The waiting gains dominate the original signed temporal increments up to the chosen errors and the cost of shortening waits by the slot intervals. Time continuity makes the total error less than one. Thus elementary integrals with stakes bounded by one exceed $k-1$ with probability at least $3/4$ if the original target is $k$. This contradicts the good-integrator property \cite[Theorem 1.2]{BD}. All observations used are at countably many deterministic times.
\end{proof}

\section{From a control to a strong decomposition}\label{sec:suff}

A scalar increasing convex function gives a submartingale on martingale input. For vector outputs the issue is to realize all the resulting scalar drifts in the target simultaneously. We use the Radon--Nikodým property in its vector measure form. A countably additive measure of bounded variation with values in $Y$, absolutely continuous with respect to a finite positive measure, has a Bochner density.

\begin{lemma}\label{lem:vector}
Suppose $Y$ has the Radon--Nikodým property. On a finite horizon let $U$ be adapted, integrable at each time and \cad\ with values in $Y$. Suppose $S$ is a real \cad\ process of class D and $S+y^*U$ is a submartingale for every $\|y^*\|\le1$. Write $D$ for the increasing predictable part of $S$ starting at zero. There is a predictable $Y$-valued $b$ of norm at most one such that
\[
 U_t-\int_{(0,t]} b_s\dd D_s
\]
is a martingale.
\end{lemma}
\begin{proof}
Apply scalar Doob--Meyer \cite[Theorem 1.1]{DM} to $S$. On the predictable sigma-field at positive times put $\mu=\E\dd D$, meaning $\mu(A)=\E\int\ind_A\dd D$. On rectangles $R=A\times(s,t]$, $A\in\F_s$, set
\[
 m(R)=\E[\ind_A(U_t-U_s)].
\]
Testing both signs of $y^*$ gives $\|m(R)\|\le\mu(R)$. Refinement of time grids gives a finitely additive set function on the rectangle algebra with the same bound, also for its variation. Approximation in $\mu$-measure extends this to a vector measure with $|m|\le\mu$. Its Bochner density $b$ has a predictable representative of norm at most one. For predictable simple functions the pathwise integral against $D$ is adapted and \cad, and the expected variation of a difference is bounded by its $L^1(\mu)$ distance. Approximation gives these properties for $b$ and variation bounded by $D$. The rectangle identities are exactly the martingale identities claimed.
\end{proof}

\begin{theorem}\label{thm:strong}
For Banach spaces $E,Y$ with $Y$ having the Radon--Nikodým property and Borel $F:[0,\infty)\times E\to Y$, the following are equivalent.
\begin{enumerate}
\item $F$ has a control on some cylinder about each point.
\item $F(C_t,X_t)$ is a strong semimartingale for all clocks and strong inputs on all stochastic bases.
\item The Brownian martingale tests of Proposition~\ref{prop:necessary} hold.
\end{enumerate}
\end{theorem}
\begin{proof}
Only sufficiency remains. The locally uniform spatial Lipschitz estimates and \eqref{eq:temporal} give \cad\ paths for the composition. At a left limit work near $(C_{t-},X_{t-})$ and distinguish whether the clock already attained $C_{t-}$ or approaches it from below. Strong measurability follows by approximating the clock from the right on countable grids and the spatial variable by simple random variables.

On a finite horizon first assume $X_0$ integrable, $M$ a true martingale and $V=\Var B$ integrable at the horizon. Shrink a control cylinder to a closed interval $J$ and a closed ball $D$ still containing the center in their relative interiors. On this smaller product take a common spatial Lipschitz bound $L$ for $g+y^*F$. With $\pi_J$ clamping to $J$, set
\[
 h_{y^*}(c,x)=\inf_{z\in D}
 \{(g+y^*F)(\pi_J(c),z)+L\|x-z\|\}.
\]
This agrees with the original scalar function there. It is convex by joint convexity in $(x,z)$, globally $L$-Lipschitz in space and increasing and right-continuous in time. For right continuity use a near minimizer at $c$. We have $|h_{y^*}(c,x)|\le K+L\|x\|$ with a common $K$. Each
\[
 h_{y^*}(C_t,X_t)+L V_t
\]
is a class D submartingale. For $s<t$ replace $C_t$ by $C_s$ and $X_t$ by $X_s+M_t-M_s$, paying at most $L(V_t-V_s)$ in the lower bound, then use conditional Jensen. One may round $C_s$ up on dyadic grids and pass to the limit by linear growth. Class D follows from the corresponding property of $M$ on this horizon and the integrable variation bound.

We spell out the localization because both the exit jump and the target space are unrestricted. There is a separable closed subspace carrying the paths of $X$, by strong measurability at countably many times and right continuity. On the resulting space-time domain take a countable cover by inner open products $U_i$ at positive distance from the complement of larger open products $W_i$ inside the respective agreement sets. At time zero and after each exit choose the first $U_i$ containing $(C,X)$ and run to the first exit from $W_i$ or the horizon. These are stopping times by the début theorem. Each path uses finitely many pieces. Indeed the closure of a \cad\ path is compact on a compact interval, so a finite subcover bounds the selected indices. Each actual exit then requires movement by a fixed positive distance.

For one piece $[P,Q]$ and one index work on the event in $\F_P$ that the piece starts before the horizon and that this index was chosen. Set the following processes equal to zero off the event and before $P$. On $[P,Q)$ put, with $F_t=F(C_t,X_t)$ and similarly for $g$,
\[
 U_t=F_t-F_P,\qquad S_t=g_t-g_P+L(V_t-V_P).
\]
At $Q$ freeze these expressions, replacing $F_Q$ by zero and $g_Q$ by $K+L\|X_Q\|$. Then $S+y^*U$ is the increment of the extended submartingale on $(P,Q]$ on the selection event, plus a nonnegative jump there of size $K+L\|X_Q\|-h_{y^*}(C_Q,X_Q)$ at $Q$. Lemma~\ref{lem:vector} applies. Both parts vanish through $P$ and are constant after $Q$ by stopping and uniqueness for the scalar compensator. They vanish off the selection event since the compensator has zero expected increment there. Restore the true endpoint by the single adapted finite-variation jump $F_Q$ on the event.

Sum these increments over pieces and indices. Stopping at the start of the first piece whose number or index exceeds $n$ reduces the martingale part to a stopped finite sum. The variation parts sum pathwise. Finally localize $M$, truncate $X_0$ and freeze $B$ just before its variation crosses a threshold, omitting the crossing jump. Up to the minimum of the corresponding stops the inputs agree, possibly except at that endpoint. Take the stop zero on the event of initial truncation. One endpoint correction gives the stopped output, with its original initial value. The increasing stops cover the horizon almost surely. Pasting the increments of the stopped decompositions on successive stochastic intervals gives the assertion.
\end{proof}

\subsection{Global decomposition in finite dimension}

\begin{proof}[Proof of Theorem~\ref{B}]
A global pair is locally bounded since each term is squeezed in time between two finite spatially convex functions. Theorem~\ref{thm:strong} therefore gives the clock assertion, which includes the fixed-time tests. Conversely the theorem gives local pairs $G_i,H_i$. Use a smooth nonnegative locally finite partition of unity $\theta_i$ with supports compactly contained in their cylinders relative to the half-space. Set $P=\sum_i\theta_iG_i$ and $N=\sum_i\theta_iH_i$, with products extended by zero. On each compact sublevel $t+|x|^2\le n$, either sum $U$ satisfies in distributions on its interior
\[
 D_x^2 U\succeq-K_n I,\qquad \partial_t U\ge-K_n.
\]
Indeed the principal terms with nonnegative cutoffs are positive, and derivatives of the cutoffs multiply only bounded values and spatial first derivatives. Choose a smooth increasing convex $\Phi$ with $\Phi'(r)\ge K_{n+1}$ for $n-1\le r\le n$, by smoothly majorizing the running maxima with a nondecreasing function. Adding $\Phi(t+|x|^2)$ to both sums makes both inequalities nonnegative. Positive convolution using future times and passage to the pointwise limit by time right continuity and the spatial Lipschitz bounds give the desired properties everywhere, including at zero. Subtraction recovers $F$.
\end{proof}

Restricting to time zero gives a global DC decomposition in the autonomous Euclidean case. For continuous time sections, Proposition~\ref{prop:own} gives the smaller filtration test as well. Indeed a scalar semimartingale adapted to a smaller filtration remains a semimartingale there by the good-integrator criterion \cite{BD}.

\section{Smaller tests and intrinsic tests}\label{sec:geometry}

\subsection{Deterministic coefficients and bounded speed}

\begin{proof}[Proof of Theorem~\ref{A}]
Sufficiency follows from Theorem~\ref{B}. Semimartingality implies tightness of the deterministic sums by the good-integrator property. We deduce local DC from that tightness in any real Hilbert space. We will also give the version for arbitrary Banach input if one tests all bounded continuous martingales from zero on this Brownian filtration, without the restriction on speed.

To test near $a\ne0$, run $W$ in direction $a/\|a\|$ up to first hitting either scalar level $\pm\|a\|$ or time $1/2$. Arrival at $a$ has positive probability. Freeze on failure. For $a=0$ wait until $1/2$. In the rest of the proof probabilities are conditional on arrival and use fresh increments. Take successive blocks
\[
 I_k=[1-2^{-k},1-2^{-k-1}],\qquad p_k=2^{-k-6},\qquad k\ge1 .
\]

In a slot of length $l$ connect $x$ to $y$ as follows. For $d_0=\|y-x\|>0$ run in the direction $(y-x)/d_0$ at unit speed until the scalar increment hits $d_0$ or $-d_0(1-p)/p$, or the slot ends. Wait after stopping. Without the time limit the first endpoint has probability $1-p$ and the mean exit time is $d_0^2(1-p)/p$ by optional stopping for Brownian motion and its square minus time. Failure, including timeout, thus has probability at most
\begin{equation}\label{eq:failure}
 p+d_0^2/(pl).
\end{equation}
Displacement is at most $d_0/p$. For $d_0=0$ wait. In what follows freeze forever on failure.

If $f$ is discontinuous at $a$, choose $x_k\to a$ with $|f(x_k)-f(a)|\ge c>0$. Use the two halves of $I_k$ to attempt $a\to x_k\to a$, taking $p=p_k$ and distances small enough that each failure probability is at most $2p_k$ and $\|x_k-a\|/p_k\le2^{-k}$. On joint success, of probability at least $1-4\sum p_k$, opposite deterministic signs oriented by $f(x_k)-f(a)$ on the two halves give a total gain at least $2nc$ through block $n$. These are admissible dyadic sums, with zeros elsewhere. The resulting martingale is continuous and bounded up to time one, by the shrinking excursions and bounded convergence. This contradicts tightness.

Suppose now that $f$ is continuous and fails local DC at $a$. Reserve the outer quarters of $I_k$ for connections to the root and back from the leaf. Write $l$ for the middle half's length. Choose a ball of radius $r_k$ about $a$ on which $f$ is bounded, so small that \eqref{eq:failure} is at most $2p_k$ for each connection, $r_k/p_k\le2^{-k}$ and $4r_k^2/l\le p_k$. By Proposition~\ref{prop:control} and Lemma~\ref{lem:large} there is a finite tree in the ball of depth at most $n$ with stopped gain at least $k$ with probability greater than $7/8$. Here $n$ depends on the block. Use stakes $\pm1$ until stopping, choosing $+1$ for a zero conditional mean, and end the tree at the stopping node. One can eliminate coincident children before applying the stopping argument, by retaining the continuation with larger conditional expected gain at each idle split of the near maximizer. The autonomous value permits padding at leaves.

In a general Banach space give each internal node a separate dyadic slot in the middle half, ancestors first. Use the continuous interpolation of Section~\ref{sec:joining} in that slot only on paths visiting this node. Put the prescribed sign of the node in the slot on \emph{every} path. All inactive paths are constant. This realizes exactly the stopped gain with deterministic coefficients.

In a Hilbert space we must also fit the tree into the available time at unit speed. Divide the middle half into equal dyadic slots of length $\delta$ with $(n+1)\delta\le l/2$. Give the slots alternating deterministic signs. At a node $x$ with children $x\pm b$ run in direction $b/\|b\|$ only when the current sign agrees with the node's stake. Stop the edge at the first endpoint hit, then use the same rule at the next node even within the current slot. When signs disagree keep the input constant. On completion, the deterministic sum is the desired gain. Subdividing a slot at hits telescopes, and all active portions of a given edge have the same sign.

For the timeout estimate first continue the alternating schedule indefinitely. At an edge start the schedule of active slots for that edge is determined by the start time and sign. By the strong Markov property the active Brownian increments in active time form a Brownian motion. The two endpoints are equiprobable and the mean active duration is $\|b\|^2$. Thus the total active duration $D$ satisfies
\[
 \E D=\sum_i\E\|Z_i-Z_{i-1}\|^2
 =\E\|Z_n-a\|^2-\|Z_0-a\|^2\le r_k^2,
\]
padding completed branches. The two signs' total durations on any interval differ by at most $\delta$. Elapsed time through the tree is at most $2D+n\delta$, giving timeout probability at most $4r_k^2/l\le p_k$.

The constructed integrand in the Hilbert case is predictable, using directions known at stopping times on the subsequent stochastic intervals, multiplied by deterministic slot indicators. It has norm zero or one. The resulting martingale in either construction is bounded and continuous up to time one, since it freezes on failure and successful excursions shrink. For each block the deterministic sum using only its tree slots reaches $k$ with conditional probability at least $7/8-5\sum_jp_j>1/2$. Each finite collection of slots can be read on one dyadic grid. This contradicts tightness and proves the theorem.
\end{proof}

\begin{corollary}
A real Banach space $E$ has the unconditional martingale differences property (UMD) if and only if for every pair of bounded continuous martingales $M,N$ from zero with values in $E,E^*$ on the same real Brownian filtration, $N_t(M_t)$ is a semimartingale in its own filtration.
\end{corollary}
\begin{proof}
Here UMD means uniform $L^2$ boundedness of deterministic sign transforms of finite $E$-valued martingale difference sequences. Apply the Banach version just proved to $q(x,x^*)=x^*(x)$. By \cite[Propositions 2.15 and 3.11]{KKV}, local DC at zero for this homogeneous form is equivalent to global DC, which is equivalent to UMD. For sufficiency use Theorem~\ref{thm:strong} and reduction of filtration. For necessity a semimartingale in its own filtration gives the required deterministic sums.
\end{proof}

\subsection{Why the speed bound depends on autonomy}

Take a nonnegative $\psi\in C_c^\infty((0,1))$ of maximum one. With $b_j=1-2^{-j}$ and $l_j=2^{-2j-2}$, $j\ge1$, put
\[
 F(t,x)=\sum_j2^{-3j}\psi((t-b_j)/l_j)\sin(2^{2j}x).
\]
The pulses are disjoint. The function and its first derivatives are continuous, including at time one, by uniform convergence. For any continuous scalar semimartingale with locally bounded quadratic variation density the composition is a semimartingale. Indeed apply Itô to partial sums. The first derivatives converge uniformly, and the second derivative terms have locally summable variations by $\sum_j2^{-3j}2^{4j}l_j<\infty$. This gives the formula in the limit by localization. Yet at peak times the spatial variation of $F_x$ on any fixed nontrivial interval grows proportionally to $2^j$, by integrating $2^j|\sin(2^{2j}x)|$. A decomposition near $(1,0)$ would bound those variations on a smaller interval by the uniform Lipschitz estimates for the two convex terms. By Theorem~\ref{B} some bounded continuous martingale defeats this $F$.

\subsection{Affine connections}

\begin{theorem}\label{thm:man}
On a smooth finite-dimensional manifold with smooth affine connection $\Gamma$, Theorem~\ref{B} holds with a local decomposition on convex normal neighbourhoods, using convexity along affinely parametrized geodesics. It suffices to test continuous $\Gamma$-martingales confined to compact subsets of coordinate neighbourhoods in one real Brownian filtration. For continuous time sections the output-filtration version holds as well.
\end{theorem}
\begin{proof}
Manifold semimartingales have \cad\ paths with left limits in the manifold and give real semimartingales under smooth tests. The two endpoint slices bound each term on a smaller cylinder by time monotonicity and local continuity of finite geodesically convex functions \cite[Proposition 1(a)]{EZ}. The local analytic condition is equivalent to its coordinate version. In a small chart, geodesic interpolation between $x,y$ differs from linear interpolation at parameter $\lambda$ by at most
$C\lambda(1-\lambda)|x-y|^2$ by \cite[Lemma 1]{EZ}. Both kinds of bounded convex terms are uniformly Lipschitz in space after shrinking. In the geodesic case extend the segment with initial velocity $\exp_x^{-1}y$ in both directions to a fixed small tangent radius and use the chord bound and $|\exp_x^{-1}y|\le C'|x-y|$. Hence changing interpolations costs at most a constant times $\lambda(1-\lambda)|x-y|^2$ in Jensen's inequality. The ordinary Jensen gap of $|x-a|^2$ is exactly this latter quantity without the constant, and its geodesic gap is at least half as large after shrinking about $a$, by the interpolation estimate. Add a large common multiple of this quadratic to the two terms. This time-uniform version of \cite[Corollaire 2]{EZ} gives sufficiency by the local proof of Theorem~\ref{thm:strong}, with smooth cutoffs for the coordinates and one jump correction at exits.

For necessity use geodesic midpoints in the finite trees. Small coordinate balls are geodesically convex by the gap estimate. The value argument applies along each geodesic. Compose its affine parametrization with the scalar probability martingale of Section~\ref{sec:joining}. Itô's formula and the geodesic equation give a connection martingale. For a connection from $x$ to $y$ use $\exp_x(u\exp_x^{-1}y)$ with a parameter martingale starting at zero and ending at $1$ or $-(1-p)/p$ with probabilities $1-p,p$. Smoothness gives a bound $\rho_k=C r_k/p_k$ on distance in the chart from $a$ throughout a block. Choose $\sum\rho_k$ sufficiently small.

Generate the candidate blocks separately from $a$ and activate a block only if all chronologically earlier candidates connected successfully. This event is known at its start. Almost surely only finitely many candidates fail by \eqref{eq:sum}, so any failures have a first one, after which the process freezes. Add the activated coordinate displacements extended constantly after each block. Uniform convergence gives continuity even at a right accumulation point.

To check the connection equation through accumulation, write for each candidate $Z$, summing repeated indices,
\[
 dZ^i=dN^i-\tfrac12\Gamma^i_{jl}(Z)\dd[N^j,N^l].
\]
After shrinking, the connection Hessian of $|x-a|^2$ dominates the identity. Itô's formula stopped at trace bracket levels gives $\E\tr[N]_{\rm end}\le2\rho_k^2$. The drift has expected variation $O(\rho_k^2)$ by bounded Christoffel symbols. Orthogonality on disjoint intervals and Doob's inequality give convergence of the activated martingale sums in the square mean of the uniform norm. Their brackets add and the drifts converge in expected variation. On active pieces the actual process equals that candidate, proving the equation. Inactive blocks contribute neither bracket nor drift. The tests of Propositions~\ref{prop:necessary} and \ref{prop:own} now apply.
\end{proof}

\section{The one-dimensional boundary}\label{sec:line}

We complete the positive assertions of Theorem~\ref{C}. The general case with the Radon--Nikodým property follows from Theorem~\ref{thm:strong}. On the line we use the structure of vector measures in the spatial variable to avoid taking any vector density on the predictable sigma-field.

\begin{theorem}\label{thm:line}
For a Borel $f:\R\to Y$ with $Y$ any real Banach space the following are equivalent.
\begin{enumerate}
\item $f$ is locally DC.
\item $f$ is continuous and its norm right derivative exists everywhere and has locally bounded norm variation.
\item $f(X)$ is a strong semimartingale for every real semimartingale $X$.
\item $f(W)$ on $[0,1]$ is a strong semimartingale for standard Brownian motion from zero in its usual filtration, with the actual composition \cad\ almost surely.
\end{enumerate}
\end{theorem}

A modification in the last test could discard a change at a fixed nonzero level. In contrast, when testing every martingale we can hold the input constant at any prescribed value.

\begin{proof}
The first two conditions are equivalent by \cite[Theorem B, p.~325, and Proposition 3.4(ii), p.~329]{VZ}, locally and then on compact intervals by subdivision. The right derivative $p=f'_+$ is right-continuous, and its integral recovers $f$ up to a constant.

\smallskip\noindent
\emph{Integration over strikes.}
On $[a,b]$ let $\eta$ be the finite-variation $Y$-valued Stieltjes measure of $p$ on $(a,b]$. Integration of $p(x)=p(a)+\eta((a,x])$ gives
\[
 f(x)=f(a)+(x-a)p(a)+\int_{(a,b]}(x-z)^+\dd\eta(z).
\]
The integral applies the bounded map $L^1(|\eta|)\to Y$ defined by $\eta$ on simple functions.

First suppose $X=X_0+M+B$ stays in $[a,b]$ on a finite horizon, with $M$ a true martingale and $V=\Var B$ integrable at the horizon. Adjoin an independent strike $z$ known at time zero with law proportional to $|\eta|$, omitting the integral if $\eta=0$. The completed product filtration is right-continuous, as seen by checking reverse conditional expectation limits on products of bounded functions. On this product space
\[
 S_t(\omega,z)=(X_t(\omega)-z)^++V_t(\omega)
\]
is a class D submartingale by the Lipschitz bound and conditional Jensen. Write $S=N+D$ by scalar Doob--Meyer.

Integrating $D_t$ against $\eta$ gives an adapted process of variation at most $\int D_T\dd|\eta|$, finite in expectation. Its paths are \cad\ by Fubini and dominated convergence. The same path regularity follows for $\int N_t\dd\eta$ by subtraction. At each time the sections are strongly measurable $L^1(|\eta|)$-valued random variables by product simple-function approximation. For $A\in\F_s$, $s<t$, we have $\E[\ind_A(N_t-N_s)]=0$ in $L^1(|\eta|)$ by testing against every strike event. The integration map therefore takes $N$ to a Bochner martingale. Subtract $V_t\eta((a,b])$ to recover the call integral. For bounded $X$ remove the integrability conditions as in Lemma~\ref{lem:tight}. In general stop on increasing intervals, freezing at the left limit on exit and correcting the endpoint separately as in Theorem~\ref{thm:strong}. This proves the third condition, which implies the fourth.

\smallskip\noindent
\emph{The single Brownian test.}
Hitting any specified $x$ before $1/2$ has positive probability. Almost surely on this event the path visits both sides of $x$ arbitrarily soon after the hit. Right continuity of the composition at the hit and the intermediate value theorem therefore force continuity of $f$ at $x$.

We adapt the embedded walk argument of Prokaj and Bondici \cite[Theorem 2.1]{PB}, also developed in \cite[Chapter 2]{Bondici}. Fix $R>0$. Write $f(W)=f(0)+M+B$ and choose $\theta\le1$ so the stopped martingale is a true martingale, the expected stopped variation is finite and $|W|\le L$ up to $\theta$ for deterministic $L$. Such stops approach one by first bounding $W$ and then using the localization in Lemma~\ref{lem:tight}. We can ensure
\[
 \inf_{|z|\le R}\big(\E|W_\theta-z|-|z|\big)>2c>0
\]
since the gap at time one is continuous and strictly positive and $W_\theta\to W_1$ in $L^1$.

Extend $W$ beyond one for sampling. From $\tau_0=0$ let $\tau_{j+1}$ be the next time at distance $h$ from $W_{\tau_j}$, with $0<h<1$. Put $m=\min\{j:\tau_j\ge\theta\}$. For $z\in h\mathbb Z$ let $N_z$ count the visits before index $m$. The conditional mean increment of the sampled distance to $z$ is $h\ind_{\{W_{\tau_j}=z\}}$. Thus
\[
 h\E N_z=\E|W_{\tau_m}-z|-|z|\ge c,\qquad |z|\le R.
\]
Truncate the index and use boundedness by $L+1$ through $m$ for the equality. For the inequality, $W$ stopped at $\tau_m$ is bounded by $L+1$. Optional sampling at $\theta\le\tau_m$ and conditional Jensen give $\E|W_{\tau_m}-z|\ge\E|W_\theta-z|$.

The conditional mean of the sampled $f$ increment on $\{j<m\}\in\F_{\tau_j}$ is $\Delta_h^2f(W_{\tau_j})/2$, where $\Delta_h^2f(z)=f(z+h)+f(z-h)-2f(z)$. Compare with the increment stopped at $\theta$, take norms and sum in expectation. Optional sampling removes the martingale part, and only the crossing step incurs a replacement error. This gives
\[
 \tfrac12\sum_{z\in h\mathbb Z}\E N_z\|\Delta_h^2 f(z)\|
 \le \E\Var_{[0,\theta]}B+2\sup_{|x|\le L+1}\|f(x)\|.
\]
The piecewise linear interpolants on grids $h=R/n$ therefore have uniformly bounded total norm of slope jumps on $(-R,R)$. If the jumps are $v_z$, then $\sum_z\|v_z\|(x-z)^+$ over interior grid points controls the interpolant. These controls vanish at $-R$ and are equi-Lipschitz. A uniformly convergent subsequence gives a common convex control for $f$ on $[-R,R]$.
\end{proof}

\subsection{A time variable in dimension one}\label{sec:pulses}

The sufficiency in Theorem~\ref{thm:line} uses autonomy in an essential way. Here is a simple obstruction which also explains the choice of $c_0$ in Theorem~\ref{D}.

\begin{proposition}
There exists a map $F:[0,\infty)\times\R\to c_0$, Lipschitz in time and uniformly $C^{1,1}$ in space, controlled on bounded cylinders by $K(t+x^2)$, such that $F(t,W_t)$ fails to be a strong semimartingale.
\end{proposition}
\begin{proof}
Take a nonnegative nonzero $\psi\in C_c^\infty((0,1))$. At each scale $h=2^{-n}$ partition $[0,1]$ into cells $[ih,(i+1)h]$. For every list of choices $\varphi_i\in\{\cos,-\cos,\sin,-\sin\}$ include one coordinate, given in cell $i$ by
\[
 h\psi((t-ih)/h)\varphi_i(x/\sqrt h)
\]
and zero after time one. Order the finite lists by scale. The values and spatial derivatives are uniformly $O(h)$ and $O(\sqrt h)$ respectively. The coordinate time derivatives and spatial second derivatives are uniformly bounded. Taking suprema gives the stated norm regularity. The quadratic remainder and temporal Lipschitz bounds give the common control.

At time one the largest absolute scalar Itô drift in this block is
\[
 h\sum_i\max\{|\Re Z_i|,|\Im Z_i|\},\quad
 Z_i=\int_0^1(\psi'-\psi/2)(r)
       \exp\big(\mathrm i W_{ih+rh}/\sqrt h\big)\dd r .
\]
The list can choose the trigonometric function and sign separately in each cell. After removing the starting phases, Brownian scaling shows that $|Z_i|$ at a fixed scale are independent with the same bounded law, independent of the scale. With $q=\psi'-\psi/2$, their second moment is
$\int_0^1\int_0^1q(r)q(s)e^{-|r-s|/2}\dd r\dd s>0$
by the strictly positive Fourier transform of the exponential kernel. The maximum is at least $h\sum_i|Z_i|/\sqrt2$, which converges in probability to a positive constant. In a strong decomposition each scalar martingale coordinate would be continuous in the Brownian filtration. Uniqueness of continuous decompositions would therefore put all the terminal drifts in one element of $c_0$, a contradiction.
\end{proof}

\section{A fixed input and Hessian tests}\label{sec:occupation}

Every $C^{1,1}$ map between a Euclidean space and a Banach space has a common control $L|x|^2/2$, with $L=\Lip(Df)$, by the first-order Taylor bound. We now examine what can go wrong without the Radon--Nikodým property. A matrix measure is always symmetric in the rest of the paper. Its variation $|Q|_*$ is taken in the nuclear norm, dual to the operator norm. Define
\begin{equation}\label{eq:defect}
 b_\delta(Q)=\sup\left\{\left|\int D^2u:dQ\right|:
 \|D^2u\|_{\infty,\op}\le1,\quad \|u\|_\infty\le\delta\right\},
 \qquad b(Q)=\lim_{\delta\downarrow0}b_\delta(Q).
\end{equation}
Use smooth periodic tests on a flat torus $K$, and compactly supported smooth tests on $\R^d$. For compactly supported $Q$ in the interior of a fundamental cube, the two limits agree. Indeed $\|Du\|_\infty\le2\sqrt\delta$ by taking directional differences at distance $2\sqrt\delta$. Multiplication by a fixed smooth cutoff between zero and one, equal to one near the support, thus costs at most a factor $1+O(\sqrt\delta)$ in the Hessian bound. Cut off and extend in both directions. We may take countable dense subfamilies of the admissible tests for each fixed amplitude bound, in $C^2$ on increasing compact supports. In particular these quantities are measurable on random measures.

\begin{lemma}\label{lem:analytic}
The equality $b(Q)=0$ is equivalent, on a flat torus $K$, to existence of $H\in L^1(K;\Sym_d)$ such that
\begin{equation}\label{eq:divdiv}
 \Div\Div Q=\Div\Div H
\end{equation}
in distributions. More precisely, if $\cH$ is the uniform closure of smooth periodic Hessians in the operator norm, then
\[
 b(Q)=\operatorname{dist}_{\cH^*}\big(Q,\operatorname{image}(L^1)\big).
\]
The image of $L^1$ is closed. If $b(Q)=0$, then $b(wQ)=0$ for $w\in L^1(|Q|_*)$. In Euclidean space for compactly supported $Q$, the zero condition also passes to $L_\#(LQL^\top)$ for any linear map $L$.
\end{lemma}
\begin{proof}
The kernel of the map from $L^1$ to $\cH^*$ is the annihilator of $\cH$. The dual of the quotient by this kernel is the weak-star closure of $\cH$ in $L^\infty$, using the nuclear norm on the $L^1$ side. Every field in this closure has zero mean and each Fourier coefficient at a nonzero frequency $k$ belongs to the span of $k\otimes k$. These are weak-star closed conditions and are sufficient for a smooth field to be a periodic Hessian by Fourier inversion. Mollification by smooth probability kernels therefore approximates each field of the dual unit ball weak-star by smooth Hessians of norm at most one. Thus the norm of the quotient is already obtained by testing on the unit ball of $\cH$. The quotient embeds isometrically, proving closedness.

An $L^1$ representative gives $b(Q)=0$ by smooth approximation and two integrations by parts. Conversely let $\rho_\epsilon$ be a smooth even probability mollifier of radius $\epsilon$. If $\|D^2u\|_{\infty,\op}\le1$, then $u-u*\rho_\epsilon$ has norm at most $\epsilon^2/2$ by symmetry and Hessian norm at most two. Hence
\[
 \|Q-Q*\rho_\epsilon\|_{\cH^*}\le 2b_{\epsilon^2/4}(Q).
\]
This proves the equivalence by closedness.

Subtracting any $L^1$ field gives the upper bound for $b$ by the distance. For the reverse bound apply Hahn--Banach to the functional $\int D^2u:dQ$ on pairs $(D^2u,u/\delta)$ with the maximum norm. Its norm is $b_\delta(Q)$. By the Riesz representation theorem we get
\begin{equation}\label{eq:split}
 Q=S+R,\qquad |R|_*(K)\le b_\delta(Q),\qquad \Div\Div S=\zeta
\end{equation}
for a finite signed measure $\zeta$. Then $b_\epsilon(S)\le\epsilon|\zeta|(K)$, so $S$ has an $L^1$ representative. This proves the distance formula.

For a smooth multiplier $w$ use $D^2(wu)=wD^2u+O_w(\sqrt\delta)$ and then approximate in $L^1(|Q|_*)$. For the pushforward test with $u\circ L$, cutting off near the original support.
\end{proof}

\subsection{The stochastic equivalence at a dense set of times}

\begin{proposition}\label{prop:alltimes}
The first two conditions of Theorem~\ref{D} are equivalent to $b(Q_t)=0$ almost surely at every time in a fixed countable dense set including the endpoints.
\end{proposition}

We first isolate an issue with jumps. A strong decomposition for a $c_0$-valued process need not be given with predictable variation part. It is the scalar predictable drifts that occur in the tests.

\begin{lemma}\label{lem:tails}
Let $Z=Z_0+N+V$ be a $c_0$-valued strong semimartingale with $V$ of locally integrable variation. Suppose each coordinate admits a decomposition with continuous finite-variation part $D_j$ starting at zero. Then $\sup_{t\le T}|D_j(t)|\to0$ almost surely.
\end{lemma}
\begin{proof}
Stop to make the variation integrable. Write $V=V^c+\sum\Delta V$ pathwise. The range of the continuous part is compact, hence its coordinate tails vanish uniformly. For $n\ge1$ let $P^n$ be the increasing predictable compensator of
$\sum_{s\le t}\sup_{j\ge n}|\Delta V_j(s)|$.
These compensators decrease to zero at $T$ almost surely, by order preservation and dominated convergence in expectation. By uniqueness of predictable finite-variation parts, the signed compensator of $\sum\Delta V_j$ equals $D_j-V^c_j$. For $j\ge n$ its variation is at most $P^n$, by compensating the sum and difference with the dominating process. These are scalar compensators of integrable-variation processes and follow by Doob--Meyer. Remove the stops to conclude.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:alltimes}]
First assume $X$ bounded. Since $Q_t$ is continuous in variation by positivity and continuity of the trace clock, vanishing on the dense set gives vanishing at every time on one event.

\smallskip\noindent
\emph{Constructing the decomposition.}
Cut off $f$ in the interior of a fundamental cube around the range and extend periodically. Approximate in $C^1$ by smooth maps $f_n$ of finite-dimensional range with common second derivative bound $L$, by convolution with product Fejér kernels. Write $X=X_0+M+B$. Finite-dimensional Itô gives
\begin{equation}\label{eq:ito}
\begin{split}
 f_n(X_t)-f_n(X_0)&=N^n_t+\int_{(0,t]}Df_n(X_{s-})\dd B_s+J^n_t+A^n_t,\\
 A^n_t&=\tfrac12\int D^2 f_n:dQ_t,
 \qquad N^n=\int Df_n(X_-)\dd M.
\end{split}
\end{equation}
Here $J^n$ sums the remainders $f_n(X_s)-f_n(X_{s-})-Df_n(X_{s-})\Delta X_s$.

The integrals against $B$ converge in variation, as do the jump sums by domination by $L\sum_s|\Delta X_s|^2/2$. For each path and time where $b(Q_t)=0$, the $A^n_t$ are norm Cauchy by testing differences $f_n-f_m$ against the dual unit ball and using \eqref{eq:defect}. Since
\[
 \|A^n_t-A^n_s\|\le (L/2)\tr(Q_t-Q_s)(K),\qquad s<t,
\]
the convergence is uniform with continuous adapted limit of finite variation.

Stop so that $\Var B$, $\tr Q_T(K)$ and $\sum_s|\Delta X_s|^2$ are integrable. Indeed localize $M$ and stop also at thresholds of its norm and these increasing processes. The crossing jump of $B$ is integrable by boundedness of $X$, bounded pre-crossing $M$ and integrability of the stopped martingale. The squared jumps of $X$ are bounded. Equation~\eqref{eq:ito} now bounds the stopped $N^n$ in supremum norm by a single integrable random variable. They are true martingales after stopping, with uniform limit a Bochner martingale by dominated convergence. Removing the stops gives a strong decomposition. No measurable selection of $L^1$ representatives is involved.

\smallskip\noindent
\emph{Detecting failure with one map.}
Fix one time $t$ from the countable set. For each $n$ select a deterministic finite list from the countable family at amplitude $1/n$ whose maximum absolute pairing with $Q_t$ is at least $b_{1/n}(Q_t)-1/n$ except on an event of probability at most $2^{-n}$. This follows by increasing finite maxima. Concatenate the lists as the coordinates of $f$. Their gradients tend uniformly to zero by the difference quotient estimate, and their Hessians are uniformly bounded. Thus the truncations converge in $C^1$ to a $c_0$-valued $C^{1,1}$ map. Use a common cutoff supported in the cube interior and equal to one near the range.

If $f(X)$ has a strong decomposition, subtract its $B$-integral and jump correction as in \eqref{eq:ito}, now defined pathwise in $c_0$. The remaining process has scalar continuous drifts $\frac12\int D^2 f_j:dQ_s$ at time $s$ for the respective coordinates $f_j$. The variation part of the bounded process $f(X)$ in any strong decomposition has locally integrable variation by Lemma~\ref{lem:tight}'s stopping argument, and the two subtracted terms have this property as well. Lemma~\ref{lem:tails} forces the maxima to vanish. Borel--Cantelli now gives $b(Q_t)=0$ almost surely.

For general inputs stop on increasing balls, taking the left limit at exit and freezing, or zero throughout when starting outside. Strong decompositions transfer to these bounded inputs and back by stopping, one endpoint correction and pasting. The measures for the bounded inputs are those of $X$ up to exit, since the continuous bracket does not charge the exit time. On each path an increasing sequence of balls eventually covers the whole path closure. This proves the proposition.
\end{proof}

\subsection{A quantitative singularity obstruction}

\begin{lemma}\label{lem:dpr}
Write the singular part relative to volume of a positive semidefinite matrix measure $Q$ as $P\nu$, where $\nu$ is positive singular and $P$ positive semidefinite. Then
\[
 b(Q)\ge\int\lambda_{\min}(P)\dd\nu.
\]
\end{lemma}
\begin{proof}
Use \eqref{eq:split} and apply \cite[Theorem 1.1 and Remark 1.3]{DPR} in flat charts to the equation $\Div\Div S-\zeta=0$. For clarity, the theorem puts the polar of the singular part of a measure solving a constant-coefficient linear differential system in the union, over nonzero frequencies, of the kernels of the principal symbol. Here the joint unknown is $(S,\zeta)$ and the principal symbol at $\xi$ is proportional to $(A,z)\mapsto \xi^\top A\xi$. Thus at $\nu$-almost every point the matrix $P-dR/d\nu$ has quadratic form zero in some unit direction. Indeed this follows from the polar statement where the joint density relative to $\nu$ is nonzero and is automatic elsewhere. In that direction $dR/d\nu$ has quadratic form at least $\lambda_{\min}(P)$. Integration and then $\delta\downarrow0$ give the claim.
\end{proof}

\begin{proof}[The counterexample in Theorem~\ref{C}]
Take planar Brownian motion stopped at first exit from the unit disk, on $[0,1]$. Then $Q_1=I_2\nu$, where $\nu$ is occupation up to the stop. The range has zero area almost surely by Fubini, since individual nonzero points are polar. The latter follows by stopping the logarithm of distance to the point on annuli. By Lemma~\ref{lem:dpr}, $b(Q_1)\ge\nu(\R^2)>0$ almost surely. Proposition~\ref{prop:alltimes} supplies the promised map. Adding the input coordinates times the same cutoff in front of the list also gives failure in the output filtration, since it then equals the natural filtration of the stopped input.

The example persists in any target containing an isomorphic copy of $c_0$ in the original Brownian filtration. In a putative strong decomposition take the quotient by the copy. The quotient martingale part is of finite variation, and each scalar projection is continuous in this filtration, hence constant. A countable norming family on a deterministic separable subspace carrying the quotient paths gives constancy in the quotient. Both parts starting at zero thus take values in the copy, so applying its bounded inverse gives the contradiction.
\end{proof}

\section{Reduction to the terminal measure}\label{sec:terminal}

For a continuous semimartingale in several variables Bevilacqua and Flandoli \cite{BF} discuss singular occupation and give densities transverse to foliations under nondegeneracy assumptions. Here we need concentration on a set of zero two-dimensional Hausdorff measure even with degeneracy, singular clocks and jumps.

\begin{lemma}\label{lem:singular}
Almost surely $\tr Q_T$ is carried by a set of zero $\cH^2$ measure.
\end{lemma}
\begin{proof}
Extend $X$ constantly after $T$, and change to the clock $s=t+\tr[X,X]^c_t$. Its continuous strictly increasing inverse consists of stopping times bounded by $s$. The time-changed semimartingale $Z$ has continuous bracket density bounded by the identity, and $\tr Q_T$ is dominated by ordinary occupation of $Z$ up to the changed horizon. Jump times do not affect this comparison. Work on each deterministic finite interval $[0,H]$ of the new clock.

We claim that for almost all $(s,\omega)$ in $ds\dd\PP$,
\begin{equation}\label{eq:flat}
 \liminf_{n\to\infty}2^{n/2}
 \sup_{0\le v\le 2^{-n}}|Z_{s+v}-Z_s|=0 .
\end{equation}
Use the usual truncation decomposition for semimartingales \cite[Theorem II.2.34]{JS}. After localization on $[0,H+1]$ we can write
\[
 Z=Z_0+\int a\dd W+N+B,
\]
where $\|a\|_{\op}\le1$, $N$ is a square-integrable purely discontinuous martingale and $B$ has finite variation. Indeed put the large jumps in $B$ and localize the compensated bounded jumps in square mean. For the continuous martingale take $a$ the predictable positive square root of the bracket density. Integrate its pseudoinverse against the martingale and fill the kernel with independent Brownian noise on an extension. The integral with the pseudoinverse is well defined since its bracket density is the range projection. The resulting continuous martingale has identity bracket, giving the stated representation by Lévy's characterization.

As $h\downarrow0$,
\begin{equation}\label{eq:freeze}
 h^{-1/2}\sup_{0\le v\le h}|Z_{s+v}-Z_s-a_s(W_{s+v}-W_s)|
 \longrightarrow0
\end{equation}
in $ds\dd\PP$-measure on $[0,H]\times\Omega$. For the continuous martingale the integrated mean square error after normalization is at most
\[
 \frac4h\int_0^h\int_0^H\E\|a_{s+r}-a_s\|_{\HS}^2\dd s\dd r\longrightarrow0
\]
by translation continuity. For $B$ integrate the variation on the moving interval in $s$ to get the pathwise bound $\sqrt h\,\Var B$. Approximate $N$ by its compensated jumps of norm larger than $\epsilon$. These have finite variation. The terminal second moment of the remaining martingale is at most
$\E\sum_{u\le H+1}|\Delta N_u|^2\ind_{\{|\Delta N_u|\le\epsilon\}}$,
which tends to zero. This is the compensated jump isometry, with the conditional means subtracted at predictable atoms \cite[Theorem II.1.33(a)]{JS}. For any square-integrable remainder $R$ starting from zero,
\[
 \int_0^H\E\sup_{0\le v\le h}|R_{s+v}-R_s|^2\dd s
 \le4h\E|R_{H+1}|^2
\]
by Doob's inequality and integration of second moments. This proves \eqref{eq:freeze}.

For Brownian motion the normalized supremum from zero is below any given $\eta>0$ at infinitely many dyadic scales almost surely. The event has positive probability by scaling and positive small-ball probability, hence probability one by the germ zero-one law. The probability of success in the first $m$ scales therefore tends to one. By scaling this probability is the same for any $m$ successive scales. Fix $m$ and apply \eqref{eq:freeze} with $h=2^{-n}$ to scales $n,\ldots,n+m-1$. Since $a_s$ is a contraction, a Brownian success at threshold $\eta/2$ gives a success for $Z$ at threshold $\eta$ outside an error set of product measure tending to zero. Let $n$ and then $m$ tend to infinity. The event of eventual failure has product measure zero. Countably many thresholds prove \eqref{eq:flat}.

For a typical path and almost every $s<H$, \eqref{eq:flat} gives infinite upper two-density of ordinary occupation at $Z_s$. Indeed an interval of length $h$ lies in the preimage of a ball of radius $o(\sqrt h)$ along a subsequence. The set of infinite upper two-density of a finite measure is $\cH^2$-null by the five-times covering lemma, taking arbitrarily small balls of mass at least $K$ times squared radius and letting $K\to\infty$. This gives the result on taking a countable exhaustion of changed time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D}]
It remains by Proposition~\ref{prop:alltimes} to pass from the terminal condition to all earlier times. Write $\mu=\tr Q_T$ and $P=dQ_T/d\mu$. Suppose $b(Q_T)=0$. Project each two-by-two principal block to its coordinate plane, pushing the measure forward. By Lemmas~\ref{lem:analytic} and \ref{lem:singular} the projected measure has zero defect and is singular. Lemma~\ref{lem:dpr} makes its density rank at most one.

This rank bound also holds before projection. Relative to the projected $\mu$, the new density is the conditional average of the corresponding positive semidefinite block of $P$ on each fiber. A null direction of this average is null for almost every contributor by positivity and disintegration in Euclidean space. Hence all principal minors of order two vanish almost everywhere. Since $P$ is positive semidefinite of trace one it has rank one, which is immediate in dimension one.

Now $0\preceq Q_t\preceq Q_T$ as measures. Every positive semidefinite matrix dominated by a rank-one matrix is a scalar multiple of it. Thus $Q_t=(d\tr Q_t/d\mu)Q_T$, which has zero defect by Lemma~\ref{lem:analytic}. This proves the theorem.
\end{proof}

The same argument shows that the instantaneous covariance must have rank at most one. On each path disintegrate the trace clock $d\tr[X,X]^c_s$ by the map $s\mapsto X_{s-}$. The normalized instantaneous covariance averages to $P(x)$ on the fiber over $x$. Positivity and trace one force equality almost everywhere on that fiber. In particular the rank restriction in Theorem~\ref{E} is necessary.

\section{Rank one with regular coefficients}\label{sec:rank}

We prove the positive direction of Theorem~\ref{E}. The basic observation is that, on the time scale of a short Brownian increment, its spatial scale is much larger than the error made by freezing a regular volatility. A test varying on an intermediate scale can be estimated along a line. The estimates must sum over all spatial scales because there is no common modulus of continuity for the Hessians.

\subsection{A uniform estimate along a line}

Let $\ell$ be the occupation density up to time one of a real standard Brownian motion $B$. For $0<r\le1$,
\begin{equation}\label{eq:local}
 \E\|\ell(\cdot-r)-\ell\|_1\le C\sqrt r .
\end{equation}
Indeed the expected squared modulus of the Fourier transform of occupation is
\[
 \int_0^1\int_0^1 e^{-\xi^2|s-t|/2}\dd s\dd t\le C/(1+\xi^2).
\]
Plancherel gives existence of the $L^2$ density and an $O(r)$ bound on the expected squared $L^2$ translation error by integrating $\min(4,r^2\xi^2)/(1+\xi^2)$. Use Cauchy--Schwarz and the finite expected length of the Brownian range enlarged by one.

For smooth $q$ with $\|q''\|_\infty\le C_0$, $\|q'\|_\infty\le a$, simultaneously on this path,
\[
 \left|\int_0^1 q''(B_s)\dd s\right|
 \le C_0\|\ell-\ell*\rho_r\|_1+Ca/r
\]
by integrating by parts against a smoothed density. For $0<a\le1$ take $r=a^{2/3}$. Thus the expected supremum is at most $C a^{1/3}$, also for $a>1$ by the trivial bound and for $a=0$ directly.

Freeze a bounded rank-at-most-one matrix $S$ at the start of an interval of length $h$. Write $SS^\top=\lambda^2ee^\top$ with $|e|=1$. If $\lambda=0$ the tested integral vanishes. Otherwise the frozen displacement in law runs along $e$ with speed coefficient $\lambda$. For smooth $g$ with $\|D^2g\|_\infty\le C_0$, $\|Dg\|_\infty\le C_0\epsilon$, the integral of $D^2g:SS^\top$ on this interval starting at $x$ has the form
\[
 h\lambda^2\int_0^1 q''(B_s)\dd s,\qquad
 q(z)=\frac{g(x+\lambda\sqrt h\,ze)}{\lambda^2 h}.
\]
Since $\|q'\|_\infty\le C_0\epsilon/(\lambda\sqrt h)$, the conditional expected supremum of its absolute value is at most
\begin{equation}\label{eq:line}
 Ch(\epsilon/\sqrt h)^{1/3}.
\end{equation}
The estimate is uniform even at small $\lambda$ because of the factor $\lambda^2$. Both the start and the matrix may be random and known at the left endpoint.

\subsection{Summing spatial scales}

Put $a_s=\sigma_s\sigma_s^\top$ and
\[
 \mathcal L(u)=\int_0^T D^2u(X_s):a_s\dd s .
\]
Jumps do not affect this time integral. Denote the smooth compactly supported tests with Hessian operator norm at most one by $\cU$. With a smooth probability mollifier set $u_\epsilon=u*\rho_\epsilon$ and $g=u_\epsilon-u_{2\epsilon}$. Uniformly over $\cU$, $g$ satisfies the bounds for \eqref{eq:line} and $\|D^3g\|_\infty\le C/\epsilon$.

\begin{lemma}\label{lem:scale}
Under \eqref{eq:rates} with $\rank\sigma\le1$ almost everywhere, for sufficiently small $h,\epsilon>0$,
\begin{equation}\label{eq:bound}
 \E\sup_{u\in\cU}|\mathcal L(u_\epsilon-u_{2\epsilon})|
 \le C\left(h+h^\alpha+
 \frac{h^{1/2+\alpha}+h^{1/2+\beta}}{\epsilon}
 +(\epsilon/\sqrt h)^{1/3}\right).
\end{equation}
\end{lemma}
\begin{proof}
Partition into intervals of length $h$ with offset averaged uniformly over $[0,h]$. Discard endpoint fragments at cost $O(h)$. On a full interval starting at $s$ replace $\sigma_{s+r}$ by $\sigma_s$ and $X_{s+r}$ by $X_s+\sigma_s(W_{s+r}-W_s)$. Almost every offset gives rank-at-most-one starting matrices almost surely. The sum of the expected frozen suprema is bounded by \eqref{eq:line} summed over the intervals.

Averaging a sum over the full left endpoints amounts to $h^{-1}\int_0^{T-h}ds$. The coefficient error costs $O(h^\alpha)$ by \eqref{eq:rates}, boundedness and Cauchy--Schwarz. The displacement error is multiplied by $C/\epsilon$ from the third derivative. Its martingale contribution satisfies
\[
 \int_0^{T-h}\E\left|\int_s^{s+r}(\sigma_v-\sigma_s)\dd W_v\right|^2\dd s
 \le C\int_0^r u^{2\alpha}\dd u\le C r^{1+2\alpha},\qquad 0\le r\le h .
\]
Cauchy--Schwarz and \eqref{eq:rates} for $R$, followed by averaging in $r\in[0,h]$, give the two displacement terms. These bounds are uniform over the tests. One may use countable dense subfamilies throughout.
\end{proof}

\begin{proof}[Positive direction of Theorem~\ref{E}]
Take $h=\epsilon^p$ where
\[
 (1/2+\min(\alpha,\beta))^{-1}<p<2 .
\]
All four terms in \eqref{eq:bound} are positive powers of $\epsilon$. Thus the series of the suprema over dyadic $\epsilon$ converges almost surely. On this one event telescoping gives
\[
 \lim_{m\to\infty}\sup_{u\in\cU}
 |\mathcal L(u)-\mathcal L(u_{2^{-m}})|=0
\]
since each smooth test is recovered in $C^2$ by mollification. At fixed smoothing scale the smoothed integral is bounded by $C\epsilon^{-2}\|u\|_\infty$. Send the amplitude to zero first and then the scale to zero. This proves $b(Q_T)=0$.
\end{proof}

The estimates apply after localization if the stopped data satisfy \eqref{eq:rates}. A finite-variation term of integrable variation satisfies the second bound with $\beta=1/2$. For a diffusion with locally bounded drift and locally Hölder volatility in space and time of any positive order, stop on compact sets. The stopped diffusion has mean square increment bound $Ch$, and Jensen gives a power bound for the volatility increments. Multiplication by a stopping indicator contributes $O(h)$ to the integrated squared error. This includes the case of a deterministic Hölder volatility.

\section{The largest possible Hessian defect}\label{sec:germ}

We will need a lower bound which persists as a positive definite covariance approaches a rank-one matrix. The smallest eigenvalue in Lemma~\ref{lem:dpr} degenerates in this limit. We instead use the zero-one law for a local seminorm and apply the differential constraint to several matrices at once.

\begin{theorem}\label{thm:maximum}
Let $\nu$ be the time occupation measure on $[0,1]$ of standard Brownian motion in $\R^d$, $d\ge2$. Almost surely, simultaneously for every finite symmetric matrix measure $Q\ll\nu$,
\begin{equation}\label{eq:maximal}
 b_\delta(Q)=b(Q)=|Q|_*(\R^d)\qquad(\delta>0).
\end{equation}
The assertion is invariant under invertible affine changes of the path.
\end{theorem}

\begin{lemma}\label{lem:equivmax}
For a finite compactly supported positive measure $\nu$ the following are equivalent.
\begin{enumerate}
\item Every symmetric $S\ll\nu$ with $b(S)=0$ vanishes.
\item Equation~\eqref{eq:maximal} holds for all $Q\ll\nu$.
\item $b(A\nu)=|A|_*\nu(\R^d)$ for each constant symmetric matrix $A$.
\end{enumerate}
These properties pass to invertible affine images, restrictions and finite sums of positive measures satisfying them.
\end{lemma}
\begin{proof}
Suppose the first property holds. On a large flat torus any $S$ with zero defect has absolutely continuous component relative to $\nu$ of zero defect, by restriction to a carrier of $\nu$ avoiding its singular component. This restriction is supported in the cube interior and may also be tested in Euclidean space. Therefore $S\perp\nu$. For $Q\ll\nu$ use \eqref{eq:split}, where $b(S)=0$. We get $|R|_*(K)\ge|Q|_*(K)$. Take the limit and use equality of the periodic and Euclidean limits. Since $b_\delta(Q)$ lies between $b(Q)$ and the variation this proves the second property, which implies the third.

Under the third property take $S=P\nu$ of zero defect. At a $\nu$-Lebesgue point $x$ of $P$ put $A=P(x)$. For a ball $D$ about $x$, subadditivity and the upper bound by variation force $b(A\nu|_D)=|A|_*\nu(D)$. By Lemma~\ref{lem:analytic}, $b(S|_D)=0$. Thus
\[
 |A|_*\nu(D)\le\int_D|A-P|_*\dd\nu .
\]
Differentiation gives $P=0$ almost everywhere. The first property is invariant under invertible affine maps by the Hessian chain rule. For sums, restrict to the sets where each summand has positive density relative to the sum and apply the first property there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:maximum}]
For $x$ in the support of $\nu$ use closed balls to define a seminorm
\[
 p_{\nu,x}(A)=\limsup_{n\to\infty}
 \frac{b(A\nu|_{B(x,2^{-n})})}{\nu(B(x,2^{-n}))}.
\]
It is Lipschitz in $A$ with constant one in the nuclear norm, and measurable in $(\nu,x)$ by the countable tests for \eqref{eq:defect}. As in Lemma~\ref{lem:equivmax}, differentiation and locality show that if $b(P\nu)=0$, then $p_{\nu,x}(P(x))=0$ for $\nu$-almost every $x$.

Fix $0<t<1$ and set $x=B_t$ for standard Brownian motion $B$. Almost surely no other time has value $x$, by polarity of points applied to the forward and reversed increments at this deterministic time. By compactness the path outside any time neighbourhood of $t$ stays a positive distance from $x$. The seminorm is thus measurable in the completed germ at zero of the pair
\[
 (B_{t+s}-B_t,\ B_{t-s}-B_t)
\]
for small $s\ge0$. In detail, translation invariance removes the center and the occupation integral can be restricted to any sufficiently short symmetric time interval about $t$ without changing the limsup almost surely. The two processes are locally independent Brownian motions. The germ zero-one law on a countable dense set of matrices now makes the seminorm deterministic. Its value is the same for every interior $t$, since the restricted pairs have the same laws on any common short interval. Rotational invariance makes the kernel $L$ of this deterministic seminorm invariant under orthogonal conjugation. Fubini yields almost surely $\ker p_{\nu,x}=L$ for $\nu$-almost every $x$.

For $A\in L$ one has $b(A\nu)=0$ on this event. Indeed at almost every center there are arbitrarily small closed dyadic-radius balls $D$ with $b(A\nu|_D)\le\epsilon\nu(D)$. A disjoint subfamily covers up to a $\nu$-null set by the Vitali covering theorem for Radon measures in Euclidean space. Subadditivity, bounding tails by variation, gives $b(A\nu)\le\epsilon\nu(\R^d)$. Let $\epsilon$ decrease to zero.

If $L\ne0$, take a basis $A_1,\ldots,A_m$. Lemma~\ref{lem:analytic} supplies fields $H_i\in L^1$ on a common large torus with
\[
 S_i=A_i\nu-H_i\dd x,\qquad \Div\Div S_i=0\quad(1\le i\le m).
\]
Brownian occupation is singular by Lemma~\ref{lem:singular} or by polarity in the first two coordinates. Apply \cite[Theorem 1.1]{DPR} to the \emph{joint} system for $(S_1,\ldots,S_m)$ in flat charts. Its singular polar is proportional to $(A_1,\ldots,A_m)$, so wave-cone membership requires one unit vector $\xi$ satisfying
\[
 \xi^\top A\xi=0\quad\text{for every }A\in L .
\]
By orthogonal invariance of $L$ every unit vector then has this property, a contradiction. Thus $L=0$. The differentiation implication for $P$ at the start of the proof now gives the first property of Lemma~\ref{lem:equivmax} on a single full-probability event.
\end{proof}

\subsection{Continuous directions with rapidly varying covariance}

\begin{proof}[Generic failure in Theorem~\ref{E}]
For a deterministic $v\in C([0,1],S^{d-1})$, let $\nu_v$ be the time occupation of $X=\int v\dd W$. For any constant symmetric $A$ and $\delta>0$, the function
\[
 v\longmapsto \E b_\delta(A\nu_v)
\]
is lower semicontinuous. On path space the tested quantity is a supremum of bounded continuous functionals, bounded by $|A|_*$. Uniform convergence of directions implies convergence in law of paths by Doob's inequality.

Every uniform neighbourhood of a given direction function contains a sequence $v_k$ whose stochastic integrals converge in law to a Gaussian martingale with piecewise constant positive definite covariance rate. To see this take a partition fine enough that the given direction varies little on each piece. Choose $d$ linearly independent unit vectors in a small spherical cap about the initial direction of each piece. Cycle through them with equal dwell times, $k$ cycles on each piece. Connect adjacent directions continuously by short spherical arcs, including at partition boundaries, changing the functions on intervals of total length tending to zero. The caps and partition oscillations can be taken small enough to keep these arcs inside the prescribed neighbourhood. Integrated covariances converge uniformly to the integral of the piecewise average of the $d$ outer products. Each average is positive definite. Gaussian finite-dimensional distributions converge and fourth moments of increments are bounded by $3|t-s|^2$, giving tightness.

The limit occupation satisfies \eqref{eq:maximal} almost surely by Theorem~\ref{thm:maximum} on each piece, spatial translation and finite addition. Consequently
$\liminf_k\E b_\delta(A\nu_{v_k})\ge |A|_*$ by lower semicontinuity on path space. The open sets
\[
 \{v:\E b_{1/n}(A\nu_v)> |A|_*-1/n\}
\]
are dense. Intersect over positive integers $n$ and rational symmetric matrices. The Baire theorem applies in the complete direction space. Monotone limits and the upper bound by $|A|_*$ give the third property of Lemma~\ref{lem:equivmax} almost surely for each $v$ in the intersection, first on rational matrices and then on all by continuity.

Intersect also with the open dense conditions that $\int_I vv^\top\dd s$ be positive definite on every nontrivial interval with rational endpoints. Density follows from the same construction. For any two closed rational intervals $I,J$ in that order with a positive gap, their occupation measures are almost surely mutually singular. The first is singular by Lemma~\ref{lem:singular}, since the trace clock is ordinary time. Conditional on Brownian increments outside the gap, the second is translated by an independent Gaussian vector with a density. Almost every translate of a finite measure gives zero mass to a given volume-null carrier of the first, by Fubini. Mutual singularity is measurable, for example by testing variation distance on a countable dense family in the unit ball of continuous functions vanishing at infinity.

On the event where this holds for every such pair, disintegrate time along $s\mapsto X_s$. Almost every conditional time law is a point mass. Otherwise two separated rational intervals would both receive positive conditional mass on a set of positive occupation measure, contradicting mutual singularity. Thus $dQ_1/d\nu_v$ is $v(s)v(s)^\top$ at the unique conditional time. This is rank one, yet $b(Q_1)=1$ by \eqref{eq:maximal}. This completes the proof.
\end{proof}

\section{A common event for Lipschitz transforms}\label{sec:path}

In this section define the dyadic sums for a continuous path on $[0,1]$ by
\[
 V_n(f,X)=\sum_{k=0}^{2^n-1}|f(X_{(k+1)2^{-n}})-f(X_{k2^{-n}})|^2 .
\]
For a fixed locally Lipschitz function of a real semimartingale, Lowther \cite[Theorems 1.2 and 1.4]{Lowther2010} gives a decomposition with remainder of zero continuous quadratic variation, and a corresponding result for a time-dependent class. Here we ask for almost sure convergence on the specified grids on one event for all Lipschitz functions. The order of the path and function quantifiers is important.

\begin{theorem}\label{thm:path}
In the setting of \eqref{eq:rates} with rank at most one, $T=1$ and $R$ continuous of finite variation, almost surely for every real Lipschitz $f$,
\begin{equation}\label{eq:qv}
 V_n(f,X)\longrightarrow\int_0^1 G_s^\top a_s G_s\dd s ,
\end{equation}
where $a_s=\sigma_s\sigma_s^\top$ and $G_s$ is the gradient at $X_s$ along the range of $a_s$, extended by zero on its orthogonal complement.

For each direction in the dense $G_\delta$ set constructed in Theorem~\ref{E}, every fixed Lipschitz function still has almost sure convergence. Yet on almost every path a residual set of real $1$-Lipschitz functions has the entire interval $[0,1]$ as its set of subsequential limits of $V_n$. For almost every standard Brownian path in dimension at least two, a residual set of such functions has a set of subsequential limits containing $[0,1]$. In both cases the residual set may depend on the path. Residual refers to uniform convergence on compact sets in the complete space of real $1$-Lipschitz functions.
\end{theorem}

\subsection{The directions of differentiability}

Write $\mu=\tr Q_1$, $P=dQ_1/d\mu$. We use the decomposability bundle $V(\mu,x)$ of Alberti and Marchese \cite{AM}. It is a measurable field of linear subspaces along which every Lipschitz function is differentiable $\mu$-almost everywhere, with the exceptional set allowed to depend on the function. We recall precisely how we test membership. For compactly supported finite $\mu$ a field $w\in L^1(\mu;\R^d)$ takes values in the bundle almost everywhere if and only if
\begin{equation}\label{eq:tangent}
 \int\nabla u_j\cdot w\dd\mu\longrightarrow0
\end{equation}
for every smooth compactly supported sequence with uniformly bounded gradients and values tending locally uniformly to a constant. This follows from the Arens--Eells criterion and the identification of the Monge--Kantorovich and decomposability bundles in \cite[(2.5), (3.1)--(3.2), Proposition 5.1(i)]{AAB}. By subtracting the constant and cutting off near the support we can test with globally small amplitudes.

\begin{proposition}\label{prop:tangent}
In the positive case of Theorem~\ref{thm:path}, almost surely the bundle at $X_s$ equals the range of $a_s$ for $\tr(a_s)ds$-almost every $s$. In both negative examples the bundle is zero $\mu$-almost everywhere.
\end{proposition}
\begin{proof}
First consider the positive case. We verify \eqref{eq:tangent} for every column of $P$, using a first-order version of Lemma~\ref{lem:scale}. Test
$\int_0^1 \nabla u(X_s)\cdot a_s e_i\dd s$
with $\|Du\|_\infty\le1$ and $e_i$ a coordinate vector. Now $g=u_\epsilon-u_{2\epsilon}$ satisfies
\[
 \|g\|_\infty\le C\epsilon,\qquad
 \|Dg\|_\infty\le2,\qquad
 \|D^2g\|_\infty\le C/\epsilon .
\]
In a frozen interval with $SS^\top=\lambda^2ee^\top$ and $\lambda>0$, take $q(z)=g(x+\lambda\sqrt h\,ze)/(\lambda\sqrt h)$. The tested integral is $h\lambda^2(e\cdot e_i)\int_0^1 q'(B_r)\dd r$. The zero-speed case contributes zero. The argument for \eqref{eq:line}, applied to a primitive of $q$, bounds the expected supremum by $Ch(\epsilon/\sqrt h)^{1/3}$. The coefficient and displacement errors are unchanged, using $Dg,D^2g$ in place of $D^2g,D^3g$. This gives \eqref{eq:bound} for the first-order functional. The same summable series and the fixed-scale estimate $C\epsilon^{-1}\|u\|_\infty$ prove \eqref{eq:tangent} on a single event. By the terminal argument, $P(X_s)$ projects onto the range of $a_s$ almost everywhere for the trace clock. The bundle therefore contains this line.

In fact its dimension is at most one $\mu$-almost everywhere for any such occupation measure. This also follows from Lemma~\ref{lem:singular} and the local form of the dimension estimate in \cite[Remark 6.3]{AAB}. Here is a direct argument using the Hessian test. The orthogonal projection $U(x)$ onto the bundle has columns satisfying \eqref{eq:tangent}. Taking $u_j=\partial_i f_j$ for Hessian tests of vanishing amplitude gives $b(U\mu)=0$. The proof of Theorem~\ref{D} by planar projections applies to $U\mu$, whose trace is carried by the same $\cH^2$-null set. Thus $\rank U\le1$ almost everywhere. For instance the bundle for the occupation of $(t,W_t)$ with $W$ real is vertical almost everywhere.

In the two negative cases $\mu$ is proportional to time occupation. By \eqref{eq:maximal}, $b(U\mu)=0$ implies $U=0$ almost everywhere. By \cite[Proposition 2.9(iv)]{AM}, $\mu$ is then carried by a purely $1$-unrectifiable Borel set, one meeting every rectifiable curve in zero length.
\end{proof}

\subsection{From derivatives to sums}

Fix a path in the positive event of Proposition~\ref{prop:tangent}. The differentiability theorem \cite[Theorem 1.1]{AM} gives $G_s$ in \eqref{eq:qv} almost everywhere for each Lipschitz $f$, with $G_s=0$ at $a_s=0$. Take a measurable version by using difference quotients along the projected coordinate vectors. The derivatives hold at almost every relevant time, while the sums sample a countable grid. To bridge this gap we shift each grid by a small fraction of a cell.

Write $M=\int\sigma\dd W$, $h=2^{-n}$ and $D_h(s)=M_{s+h}-M_s$. For each $\theta=1/m$, $m\ge1$, set
\[
 w_h(s)=\theta^{-1}\ind_{\{\{s/h\}<\theta\}},\qquad
 K_h(s)=w_h(s)D_h(s)D_h(s)^\top/h
\]
on $[0,1-h)$, and zero elsewhere. The inner braces denote fractional part. Almost surely, simultaneously for these $\theta$,
\begin{equation}\label{eq:weak}
 K_h\rightharpoonup a\quad\text{weakly in } L^2(ds).
\end{equation}
Indeed the conditional moments of $|D_h|/\sqrt h$ through order eight given $\F_s$ are uniformly bounded by martingale moment inequalities. The matrix
$D_h(s)D_h(s)^\top-\int_s^{s+h}a_r\dd r$
has conditional mean zero. Its entries divided by $h$, integrated against any fixed bounded deterministic test times $w_h$, have variance $O_\theta(h)$ since disjoint time intervals give zero covariance. This gives almost sure convergence to zero on a countable dense family by dyadic summability. The sliding average of $a$ converges in $L^2$ pathwise and $w_h$ converges weak-star to one. For boundedness of $\|K_h\|_2$ apply the same disjoint-interval argument to $|D_h|^4/h^2$ minus its conditional mean. This proves \eqref{eq:weak} on a common event, so one may now use path-dependent $L^2$ tests.

Let $P_s$ project onto the range of $a_s$. Pairing \eqref{eq:weak} with $I-P_s$ shows that the squared perpendicular increment integrated with weight $w_h/h$ tends to zero. The continuous finite-variation increment has the same property by the product of its modulus of continuity and total variation divided by $\theta$. Hence in $f(X_{s+h})-f(X_s)$ we may replace the displacement by $P_sD_h(s)$ with error vanishing in that weighted square norm. The error of linearization along the line is at most $|D_h(s)|\epsilon_h(s)$ with $\epsilon_h$ bounded and tending to zero almost everywhere, by tangential differentiability and continuity of $M$. Cauchy--Schwarz and the $L^2$ bound in \eqref{eq:weak} make this error negligible as well. Pair with $G_sG_s^\top$ to see that the integral of the squared increments with weight $w_h/h$ tends to the right side of \eqref{eq:qv}.

That integral averages sums with grid shifted by $r\in[0,\theta h]$, omitting the final interval. Almost surely
\[
 \limsup_n\sum_{k<2^n}\sup_{0\le r\le\theta h}|X_{kh+r}-X_{kh}|^2
 \le C\theta .
\]
For $M$ the conditional expectations of the summands are $O(\theta h)$ and their centered sum has second moment $O(\theta^2h)$ by the fourth-moment maximal inequality and disjointness. For $R$ the sum tends to zero by continuous finite variation. The triangle inequality for the square norm over shifts and indices bounds the limiting discrepancy of the square roots by $C'\Lip(f)\sqrt\theta$. The last mesh increment tends to zero by continuity. Let $m\to\infty$ to get \eqref{eq:qv}. The same argument on dyadic initial subintervals and monotonicity of the partial sums give convergence uniform in the upper time endpoint for each $f$.

For either negative example each fixed Lipschitz function still has almost sure convergence. Indeed $X_s$ has a density at every $s>0$ by positive definiteness of the integrated covariance. Rademacher and Fubini give full differentiability at $X_s$ for almost every $s$, almost surely for that function. The argument from \eqref{eq:weak} onward applies with the full gradient.

\subsection{Oscillation on a residual set}

Fix a path in either negative case with the purely unrectifiable carrier and the usual weak convergence of dyadic matrix quadratic variation measures in time to $a_s\dd s$. The latter holds almost surely by the same centered-increment estimate on grid intervals, using a countable dense family of continuous time tests and the trace bound. Taylor expansion gives, simultaneously for all smooth real $f$,
\[
 V_n(f,X)\longrightarrow E(f):=\int\nabla f^\top P\nabla f\dd\mu .
\]
We show that smooth $1$-Lipschitz functions of arbitrarily small energy are dense, as are those of energy arbitrarily close to $\int\lambda_{\max}(P)\dd\mu=1$.

Choose a compact purely $1$-unrectifiable $K$ carrying all but arbitrarily small $\mu$-mass. We detail the flattening step, related to the perturbation results of Bate \cite{Bate} and to locally flat approximation \cite{AGPP}. In a large closed ball containing $K$, the path range and the compact set of approximation in its interior, give length cost $\eta\in(0,1)$ inside the $r$-neighbourhood of $K$ and one elsewhere. The induced distances $d_r$ converge uniformly to Euclidean distance as $r\downarrow0$. Indeed nearly minimizing curves have bounded length for fixed $\eta$. Parametrize at constant speed and pass to a uniformly convergent subsequence. The length of the limit outside $K$ is bounded by the liminf of costs, by lower semicontinuity on finite unions of closed parameter intervals away from $K$. This is the full length by pure unrectifiability and the curve area formula. The argument allows the two endpoints to converge along the subsequence and thus gives uniformity by compactness.

Given a $1$-Lipschitz $f$, the infimum of $f(y)+d_r(x,y)$ over the ball approximates $f$ uniformly there, has Euclidean Lipschitz constant at most one and has local Lipschitz constant at most $\eta$ near $K$. Extend with the same global bound and mollify at sufficiently small radius. We get a smooth approximant $g$ with $|\nabla g|\le\eta$ near $K$, proving the low energy assertion.

For high energy choose finitely many disjoint compact subsets $K_i$ of $K$ losing arbitrarily little mass and unit directions $e_i$ with
$e_i^\top P e_i\ge\lambda_{\max}(P)-\eta$ on $K_i$, by a finite net and inner regularity. In disjoint neighbourhoods where $|\nabla g|\le\eta$ take smooth cutoffs $0\le\chi_i\le1$ equal to one near $K_i$. Add to $g$ the function
\[
 (1-3\eta)\sum_i r'\chi_i(x)\,p(e_i\cdot x/r'+c_i)
\]
for small $\eta$, with $p$ a smoothed periodic triangular wave, $|p'|\le1$ and $|p'|=1$ except on a fraction at most $\eta$ of a period. Choose $r'$ small enough that the cutoff derivative cost is at most $\eta$ and the perturbation uniformly small. By averaging each phase $c_i$ we can make the exceptional mass in $K_i$ at most $\eta\mu(K_i)$. Thus the Lipschitz bound remains one, and on the good sets the gradients differ from $\pm e_i$ by at most $4\eta$. This gives the claimed high energy limit.

Convex combinations of the two approximants remain in the Lipschitz ball and can be kept in the given neighbourhood of $f$. Continuity of $E$ on the segment gives every intermediate energy up to arbitrarily small error. For rational $q\in[0,1]$ and integer $m\ge1$, the union over $n\ge m$ of $\{|V_n-q|<1/m\}$ is therefore open dense. Baire and closedness of the set of subsequential limits give the assertions. In the one-driver case $V_n$ is bounded by the path's own sum of squared increments, tending to one. This completes the proof of Theorem~\ref{thm:path}.

\section{Further questions}

Theorem~\ref{C} leaves a target-space question. For which Banach spaces $Y$ does every locally DC mapping from $\R^2$ to $Y$ preserve strong semimartingales? The Radon--Nikodým property suffices and a copy of $c_0$ precludes this conclusion. On the line, integration against a vector measure avoids a density altogether.

For a single continuous deterministic direction, Theorem~\ref{D} is an exact test in terms of the random occupation measure. It would be useful to have a deterministic characterization in terms of the direction function. Theorem~\ref{E} shows that a positive power modulus suffices, while the uniform topology admits a residual set with maximal defect.

\end{document}